\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.95in,centering,
            headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,breaklinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  allbordercolors={0 0 0},
  pdftitle={Sharp Bounds for Missed Mass with a Fixed Budget of Generative Queries},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Minimax tail probabilities for observed-label prediction sets},
  pdfkeywords={missed mass, missing mass, generative queries, occupancy, large deviations}}
\usepackage{iftex}
\ifPDFTeX
  \input{glyphtounicode}
  \pdftrailerid{}
\fi
\makeatletter
\def\ps@paper{%
  \def\@evenhead{\normalfont\small\thepage\hfil\scshape Qian Peng and Peiwei Wu}%
  \def\@oddhead{\normalfont\small\scshape Missed mass with a fixed query budget\hfil\normalfont\small\thepage}%
  \let\@evenfoot\@empty\let\@oddfoot\@empty}
\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \centering\small\textbf{#1.}\enspace #2\par
  \vskip\belowcaptionskip}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ps}{P^\star}
\newcommand{\Es}{\E^\star}
\newcommand{\Pn}{P_{n,p^-}}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Pois}{Pois}
\DeclareMathOperator{\Bin}{Bin}

\title{\LARGE\bfseries Sharp Bounds for Missed Mass\\[3pt]
       with a Fixed Budget of Generative Queries}
\author{Qian Peng\thanks{Corresponding author.
  \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
A prediction set built from samples of a generator can omit labels that
carry substantial probability under the target law. We study the chance
that the omitted mass is at least $\alpha$ when only observed labels may
be returned. On $d$ labels, let $q_i\le Rp_i$ relate the target and query
laws, and allow $\lfloor\lambda d\rfloor$ independent queries, including
null responses. For $R>1$, $\lambda>R$ and $R/(e\lambda)<\alpha<1$, the
minimax failure probability is of order $d^{-1/2}e^{-dI}$. We give a
variational formula with a unique optimizer for the positive rate $I$.
A target with $d-1$ equal masses and one residual mass attains this
order. We characterize the target sequences that attain it under
their respective worst query laws. We obtain the power of $d$ by
estimating the missed mass and the exact query count jointly.
In a lattice example, the unit interval starting at the threshold
contains no attainable value of the scaled missed mass, even though
the tail has the sharp order.
\end{abstract}

\section{Prediction from observed labels}\label{sec:model}

At a fixed input, a generator returns one label or a null response on
each query. A prediction rule then reports a set of labels.
If a fresh target label has law $q$, the
conditional probability that it falls outside the reported set $S$ is
$1-q(S)$. This quantity varies from sample to sample. How often can it
reach or exceed a prescribed tolerance, even when the rule uses its entire budget?

Let $[d]=\{1,\ldots,d\}$ and fix
\[
 R>1,\qquad \lambda>R,\qquad \frac{R}{e\lambda}<\alpha<1,
 \qquad n=\lfloor\lambda d\rfloor .
\]
Before sampling, choose a law $q$ on $[d]$ and a law $p$ on
$\{0\}\cup[d]$ with $q_i\le Rp_i$ for $i\in[d]$. The symbol $0$ denotes
a null response. A rule $\mathcal A$ may use private randomness and stop
after at most $n$ independent draws from $p$. Every response counts
against the budget. The output $S_{\mathcal A}$ must be a subset of the
labels observed. We study the minimax probability
\[
 V_d=\inf_{\mathcal A}\ \sup_{p,q}
      \Pr\{1-q(S_{\mathcal A})\ge\alpha\}.
\]
Reporting $[d]$ would eliminate all risk if unseen labels were allowed.

\paragraph{Relation to the missing mass.}
When the sampling and target laws coincide and all observed labels are
reported, the omitted probability is the classical missing mass.
On a finite alphabet, Berend and Kontorovich~\cite[Theorem~5]{BK}
show that every maximizer of its expectation has equal masses except
possibly for one heavier atom. McAllester and Ortiz~\cite{MO}, Berend
and Kontorovich~\cite{BK13}, and Ben-Hamou, Boucheron, and
Ohannessian~\cite{BBO} bound deviations from the mean for a fixed
sample size. Under a Shannon entropy constraint, Long studies the
maximizers of the expectation~\cite{LongHexA} and the minimax squared
error of estimating the missing mass~\cite{LongHexB}.

Long~\cite[Proposition~4.1, Theorems~12.1 and~13.3]{Long26}
also proves that the same one-heavy form suffices to maximize the
exponential moment of the Poissonized missing mass at a positive tilt.
For a fixed sample size and a nonzero tilt, he bounds the number of
distinct positive masses at a maximizer of the moment. For the tail
itself he gives a support bound for a maximizer and determines when
the maximum is one.

Here the generator can undersample a label relative to the target.
We seek the largest probability of crossing a fixed threshold over
both laws. Poissonization simplifies the exponential moment but
makes the total count random. How often does the missed mass fall
in a short interval at the threshold while the total count equals
the budget?

\paragraph{Reduction to one law.}
We may generate all $n$ draws in advance. A rule that stops early
never reads the unused suffix, so its output law is unchanged.
For each complete path, averaging over the rule's private randomness
gives a probability distribution on subsets of the observed labels.
This is the full-history kernel associated with the rule. Conversely,
any such kernel can be sampled after all $n$ queries. On
every sample path, the set $S_n$ of all distinct nonzero responses
contains the output of every allowed rule, even one that stops early.
Thus returning $S_n$ minimizes missed mass for every $(p,q)$.

For fixed $q$, we leave nulls unchanged and independently retain each response
$i\in[d]$ with probability $q_i/(Rp_i)$, replacing it by $0$ otherwise.
Labels with $p_i=0$ never occur. The resulting draws have law
\[
 p^-_i=q_i/R\quad (i\in[d]),\qquad p^-_0=1-1/R.
\]
Thinning can only remove labels from $S_n$. Since $p^-$ is admissible,
it maximizes the tail at every threshold for this $q$. Write $P_{n,p}$
for the law of $n$ draws and put $Y=d(1-q(S_n))$. We have the exact
identity
\[
 V_d=\sup_q \Pn(Y\ge\alpha d).
\]
Under $p^-$ the number of non-null responses has law $\Bin(n,1/R)$.
Given their number, these responses are independent draws from $q$.
For uniform $q$, $Y$ then counts empty boxes in the classical
occupancy problem. Dupuis, Zhang, and Whiting~\cite{DZW} give refined
large deviation estimates for the fraction of occupied boxes with
a fixed number of balls. Here the number of balls is random, and
for a general $q$ each empty box contributes its own weight.
Thinning orders the tail probabilities, but it need not order the
probabilities of short intervals.

\subsection*{The rate and the sharp bounds}
\phantomsection\addcontentsline{toc}{subsection}{The rate and the sharp bounds}
All logarithms are natural. For $s\ge0$, $t>0$ and $z\ge0$, define
\[
 \begin{aligned}
  a&=t/R, & b&=(s-a)_+,\\
  D(z)&=1+e^{(s-a)z}-e^{-az}, & f(z)&=\log D(z),\\
  g(z)&=f(z)-bz, & H(s,t)&=b+\max_{0\le z\le1}g(z).
 \end{aligned}
\]
Dependence on $(s,t)$ is implicit in the functions of $z$. Set
\[
 \Phi(s,t)=s\alpha-t+\lambda+\lambda\log(t/\lambda)-H(s,t),
 \qquad I=\sup_{s\ge0,\,t>0}\Phi(s,t).
\]

\begin{theorem}[Fixed query budget]\label{thm:main}
The rate satisfies $0<I<\infty$. There is a unique maximizing pair
$(s,t)$, with $s>0$. At this pair let $r$ be the unique maximizer of
$g$ on $[0,1]$. Then $0<r\le1$ and
\[
 V_d=\Theta_{R,\lambda,\alpha}\!\left(d^{-1/2}e^{-dI}\right).
\]
The upper bound holds for the rule returning $S_n$ uniformly over all
admissible laws. For the target
\[
 q^{(d)}=\left(\frac rd,\ldots,\frac rd,1-\frac{(d-1)r}{d}\right)
\]
and query law $p^-$, even $\Pn(\alpha d\le Y<\alpha d+r)$ has this
order. The comparison constants and starting dimension may be chosen
uniformly on compact subsets of the open parameter range.
\end{theorem}

The interval assertion concerns $S_n$ alone. The lower bound for the
tail applies to every rule by inclusion. The theorem determines the
exponential rate and the power of $d$, leaving the leading constant
open. In the five-label example in Section~\ref{sec:checks}, the
uniform target has a larger tail probability than $q^{(5)}$.

\paragraph{Why the query count matters.}
We first let the total count be Poisson with mean $td$ and tilt the
law by a factor proportional to $e^{sY}$. The scaled missed mass is
then a sum of independent weighted indicators. For the target in
Theorem~\ref{thm:main}, the first interval of width $r$ at $\alpha d$
has tilted probability of order $d^{-1/2}$. Requiring the exact total
as well brings the joint probability down to order $d^{-1}$. When
we undo the tilt and condition on the total, the original Poisson
probability in the denominator restores a factor of order $\sqrt d$
and changes the exponential rate. To bound the tail uniformly, we
track how much each target loses in the exponential moment. This loss
also determines which target sequences attain the sharp order.

\section{A moment bound for every target}\label{sec:envelope}

Write $x_i=dq_i$. We call $(x_1,\ldots,x_d)$ the spectrum of the target.
Its mean is one, but individual weights can be as large as $d$. We need
a bound on $\sum_i f(x_i)$ valid on this entire range.
Subtracting the linear term $bz$ from $f(z)$ leaves a bounded
remainder even when a single weight grows with the dimension.

\begin{lemma}[Supporting line]\label{lem:gap}
For $s>0$, put $m=\min(s,a)$ and $c=|s-a|$. The maximizer of $g$ on
$[0,1]$ is $r=\min(1,z_0)$, where
\[
 z_0=\begin{cases}
 m^{-1}\log(1+m/c),&c>0,\\
 +\infty,&c=0 .
 \end{cases}
\]
With $\gamma=g'(r)$ define the tangent gap $\delta$ and total loss
$\Delta$ by
\begin{equation}\label{eq:gap}
 \delta(z)=g(r)+\gamma(z-r)-g(z),\qquad
 \Delta=dH(s,t)-\sum_{i=1}^d f(x_i)=\sum_{i=1}^d\delta(x_i).
\end{equation}
The gap is nonnegative on $[0,\infty)$ and vanishes only at $r$.
For every $0<\epsilon<r$ it is bounded away from zero when
$|z-r|\ge\epsilon$. Near $r$ it is at least $c_1(z-r)^2$ for some
$c_1>0$.
\end{lemma}

\begin{proof}
For every $s>0$ we can write
\[
 g(z)=\log(1+w(z)),\qquad w(z)=e^{-cz}(1-e^{-mz}).
\]
Since $w'(z)=(c+m)e^{-(c+m)z}-ce^{-cz}$, the function increases up
to $z_0$ and decreases thereafter if the peak is finite. Wherever
$w'\ge0$,
\[
 w''(z)=c^2e^{-cz}-(c+m)^2e^{-(c+m)z}<0.
\]
Thus $g$ is strictly concave on its increasing part, with $g''(r)<0$
even when $r$ is the peak. The tangent at $r$ has $\gamma\ge0$ and
$\gamma(1-r)=0$. It dominates $g$ up to $z_0$ by concavity and beyond
$z_0$ because the line is nondecreasing while $g$ decreases. Since
$\sum_i x_i=d$, the linear terms in the gaps sum to
$d\gamma(1-r)=0$, which proves~\eqref{eq:gap}.

The gap decreases strictly on $[0,r]$ and increases strictly on
$[r,\infty)$. Its two values at
$r\pm\epsilon$ therefore give the positive lower bound away from $r$.
The local quadratic bound follows from $\delta(r)=\delta'(r)=0$ and
$\delta''(r)>0$.
\end{proof}

For $q^{(d)}$ the residual weight is $z_d=d(1-r)+r$. Either $r=1$ or
$\gamma=0$. As $0\le g\le\log 2$, we obtain
\begin{equation}\label{eq:attain}
 0\le\Delta=g(r)-g(z_d)\le\log 2 .
\end{equation}
At $s=a$, the function $g(z)=\log(2-e^{-az})$ increases on the whole
half-line. Here $g(1)$ alone cannot bound each summand, but the
positive slope $\gamma$ gives
$\delta(z)\ge g(1)+\gamma(z-1)-\log 2$. Even a label with $q_i\to0$
forces diverging loss if $dq_i\to\infty$ in this regime.

\section{The optimizing tilt}\label{sec:tilt}

The two variables $s$ and $t$ control the missed mass and total count,
respectively. We determine the unique pair that maximizes $\Phi$ and
identify the thresholds for which $s=t/R$. At that equality, the
positive part in $b$ requires a separate differentiability argument.

\subsection{Existence and strict concavity}

Since $H\ge s-t/R$,
\[
 \Phi(s,t)\le -(1-\alpha)s-(1-1/R)t+\lambda+\lambda\log(t/\lambda).
\]
The right side tends to $-\infty$ as $s+t\to\infty$ or $t\downarrow0$.
Continuity of $H$ thus gives a finite maximum. At $s=0$, both $f$ and
$H$ vanish, and the best value is zero at $t=\lambda$. Holding
$t=\lambda$ fixed and letting $s\downarrow0$ gives $b=0$ and
\[
 f(z)=sze^{-(\lambda/R)z}+O(s^2)
 \qquad\text{uniformly for }0\le z\le1 .
\]
As $\lambda>R$, the linear coefficient has maximum $R/(e\lambda)$ at
$z=R/\lambda$. Thus $\alpha>R/(e\lambda)$ makes $\Phi(s,\lambda)>0$
for small positive $s$. Every optimizer is interior.

Set $\theta=\log t$ and $\nu=t(1-1/R)$. Regrouping gives
\begin{equation}\label{eq:convex}
 t+H(s,t)=\nu+\max_{0\le z\le1}
 \left\{\log\!\left(e^{sz}+e^{az}-1\right)+(1-z)\max(s,a)\right\}.
\end{equation}
For fixed $z$ the argument of the logarithm is
$e^{sz}+\sum_{j\ge1}(z/R)^j e^{j\theta}/j!$. H\"older's inequality
for this sum gives convexity of its logarithm in $(s,\theta)$. The
other term in braces is also convex. The summand $\nu$ gives strict
convexity along segments with different endpoint values of $\theta$.

On a segment with $\theta$ fixed and $s$ varying, the maximizing
$z$ at any interior point is positive by Lemma~\ref{lem:gap}.
For this $z$ the logarithm has the form $\log(e^{sz}+C)$ with $C>0$,
strictly convex in $s$. Applying the strict chord inequality at this
$z$ and bounding each endpoint by its maximum proves strict convexity
in~\eqref{eq:convex}. Hence $\Phi(s,e^\theta)$ is strictly concave.
Its unique maximizer is the only interior stationary point.

\subsection{Stationarity and the equality curve}\label{sec:equality}

For $s>0$ and $s\ne a$, we can differentiate
$H=\max_{0\le z\le1}\{f(z)+(1-z)b\}$ at $z=r$, holding $r$ fixed.
Indeed, a perturbation of $(s,t)$ changes $H$ by an amount
between the changes in the objective at the old and new maximizers.
As the perturbation tends to zero, the new maximizer converges to the
old one by Lemma~\ref{lem:gap}, even when $z_0=1$. The two evaluations
therefore give the same first derivative.

At $s=a$ we have
$g'(1)=ae^{-a}/(2-e^{-a})>0$. This derivative in $z$ stays positive
in a neighborhood of the pair $(s,t)$. By unimodality, $r=1$
throughout that neighborhood. Thus $H=f(1)$ is smooth there despite
the positive part in $b$.

From here on, we use the maximizing pair unless specified otherwise.
Write
\[
 u(z)=\frac{e^{(s-a)z}}{D(z)},\qquad
 \mu(z)=\frac{az}{D(z)},\qquad \eta=\ind_{\{s>a\}}.
\]
At fixed $z$ we have $f_s=zu(z)$ and $tf_t=-az(1-1/D(z))$.
The equations $\alpha=H_s$ and $\lambda=t+tH_t$ become
\begin{equation}\label{eq:means}
 \alpha=ru(r)+(1-r)\eta,\qquad
 \lambda=\nu+\mu(r)+a(1-r)(1-\eta).
\end{equation}
When $s=a$, the terms containing $1-r$ vanish. In all cases
$\nu<\lambda<t$ since $r>0$ and $D(r)>1$.

\begin{proposition}[Equality curve]\label{prop:curve}
Write $U(a)=(2-e^{-a})^{-1}$. For fixed $R,\lambda$, define
\begin{equation}\label{eq:curve}
 \lambda=a_*\big(R-1+U(a_*)\big),\qquad \alpha_*=U(a_*),
\end{equation}
where the positive solution $a_*$ is unique. The sign of $s-t/R$
is the sign of $\alpha-\alpha_*$. At equality, $(s,t)=(a_*,Ra_*)$,
$r=1$, and
\[
 I=a_*(2\alpha_*-1)+\lambda\log(Ra_*/\lambda)+\log\alpha_* .
\]
\end{proposition}

\begin{proof}
The function $a\mapsto a(R-1+U(a))$ increases from zero to infinity.
Its derivative is $R-1+U(a)-ae^{-a}U(a)^2>0$, using $ae^{-a}\le1/e$.
Also $R/(e\lambda)<1/e<1/2<\alpha_*<1$. At $s=a$,
\eqref{eq:means} forces~\eqref{eq:curve}. Conversely, \eqref{eq:curve}
gives an interior stationary point at $(a_*,Ra_*)$ for
$\alpha=\alpha_*$. Substituting in $\Phi$ gives the rate displayed
above.

Near any admissible parameter triple, the upper bound on $\Phi$ in
Section~\ref{sec:tilt} confines all maximizing pairs to a common compact
set. Along a convergent sequence of triples, every subsequential limit
of maximizing pairs maximizes the limiting objective by continuity.
Uniqueness therefore gives continuity of the maximizing pair.

At fixed $a,r$, the function $u(r)$ increases with $s$ and equals
$U(ar)$ at $s=a$. By~\eqref{eq:means}, $s\ge a$ implies $\alpha>1/2$,
whereas $s\le a$ implies
\[
 \alpha\le rU(ar)\le U(a)\le U(\lambda/R)<1.
\]
Indeed, $zU(az)$ is increasing by the derivative calculation above
and $a>\lambda/R$. These inequalities fix the sign near both endpoints
of the allowed $\alpha$ interval. Continuity and the single equality
point fix it throughout.
\end{proof}

\section{Recovering the exact query count}\label{sec:counts}

Under a law $P_t$ take independent counts
\[
 X_0\sim\Pois(\nu d),\qquad X_i\sim\Pois(ax_i)\quad(1\le i\le d).
\]
Let $L=\sum_{i=1}^d X_i$, $T=X_0+L$ and $A_i=\ind_{\{X_i=0\}}$.
Define $Y=\sum_i x_i A_i$ on this space as well.
Since $\nu+a=t$, we have $T\sim\Pois(td)$. Dividing the joint mass
by $P_t(T=n)$ on $\{T=n\}$ gives the multinomial law with probabilities
$\nu/t=1-1/R$ and $ax_i/(td)=q_i/R$. Hence conditional on $T=n$,
$Y$ has precisely the law of the scaled missed mass under $\Pn$.

\paragraph{The tilted law.}
Since $\E_t e^{sx_iA_i}=D(x_i)$, we can define a probability law by
\[
 \frac{d\Ps}{dP_t}=\exp\!\left(sY-\sum_i f(x_i)\right).
\]
The factorization preserves independence and leaves $X_0$ unchanged.
At a label of weight $z$ the probability of a miss under $\Ps$ is
$u(z)$, and the mean count is $\mu(z)$. A zero weight is always missed.
For $z>0$ the count conditional on being seen is Poisson of parameter
$az$ conditioned to be positive. Its first two factorial moments give
\begin{equation}\label{eq:positive}
 \begin{aligned}
 h(z)=\Es[X_i\mid A_i=0]&=\frac{az}{1-e^{-az}},
 & 0\le h(z)-az&=\frac{az}{e^{az}-1}\le1,\\[2pt]
 \Var^\star(X_i\mid A_i=0)&=h(z)(1+az-h(z))\le h(z),
 & (1-u(z))h(z)&=\mu(z).
 \end{aligned}
\end{equation}
For each possible indicator pattern, the positive counts remain
independent. Summing the variance bounds gives
$\Var^\star(L\mid (A_i))\le(a+1)d$.

\paragraph{Point probabilities.}
Fix a finite $B\ge0$. A Poisson variable of mean $\rho d$
has maximal point mass
$O(d^{-1/2})$ and mass $\asymp_B d^{-1/2}$ at every integer within
$B\sqrt d$ of its mean, uniformly for $\rho$ in a compact subset of
$(0,\infty)$. The same holds for a binomial variable with $d$ trials
and success probability in a compact subset of $(0,1)$. Here and
below, $\asymp$ means upper and lower bounds by positive constant
multiples. Dependence on the fixed model parameters is implicit.

These estimates follow from the trapezoid rule applied to
$\int_1^k\log x\,dx$. The error on $[j,j+1]$ is $O(j^{-2})$ by the
second derivative, so summation gives
$\log k!=(k+\tfrac12)\log k-k+O(1)$. For $k\ge1$ and $v=k/d$,
\[
 \log\Pr\{\Pois(\rho d)=k\}
 =-\tfrac12\log k-d\big[\rho-v+v\log(v/\rho)\big]+O(1).
\]
For $\Bin(d,p')$, with $v$ bounded away from zero and one, the first
term is $-\tfrac12\log d$ and the bracket becomes
$v\log(v/p')+(1-v)\log((1-v)/(1-p'))$. Each bracket vanishes to
second order at the mean fraction. Ratios of consecutive masses put
a mode within one of the mean in both cases, proving the maximal bounds.

\paragraph{Change of measure.}
For the exact budget this calculation yields
\begin{equation}\label{eq:denom}
 P_t(T=n)\asymp d^{-1/2}e^{-dJ},\qquad
 J=t-\lambda+\lambda\log(\lambda/t).
\end{equation}
The floor changes $d$ times the Poisson bracket by $O(1)$ because
$|n-\lambda d|<1$ and the derivative is bounded near $\lambda$.
For any interval or ray $E\subseteq[y,\infty)$, conditioning and
undoing the tilt give
\begin{equation}\label{eq:transfer}
 \Pn(Y\in E)=
 \frac{\exp(dH-\Delta-sy)}{P_t(T=n)}
 \Es\!\left[e^{-s(Y-y)}\ind_{\{Y\in E,\,T=n\}}\right].
\end{equation}
Since $I=s\alpha-H-J$, the factor outside the expectation satisfies
\begin{equation}\label{eq:outside}
 \frac{\exp(dH-\Delta-sy)}{P_t(T=n)}
 \asymp \sqrt d\,\exp\{-dI-\Delta-s(y-\alpha d)\}.
\end{equation}
Dividing by the count probability under the original Poisson law
restores a factor of order $\sqrt d$ and adds $dJ$ to the exponent.
For $q^{(d)}$ and $y=\alpha d$, it remains to show that the first
strip $E=[y,y+r)$ and the exact count $T=n$ have joint probability
of order $d^{-1}$ under $\Ps$.

\section{Joint bounds for missed mass and count}\label{sec:strips}

We call $[y,y+w)$ a strip of width $w$ in the scaled missed mass.
The upper bound uses part of the loss from~\eqref{eq:outside}. This
is necessary for highly concentrated targets. For instance, if
$q=(1,0,\ldots,0)$, then $Y$ takes only the values $0,d$. Some unit
strip has probability at least $1/2$, and every fixed-width strip
starting at $\alpha d$ is eventually empty. In that example,
$\Delta\ge(d-1)\delta(0)$.

\begin{lemma}[Uniform upper bounds]\label{lem:upper}
Fix $w>0$ and write $E_y=[y,y+w)$. Uniformly in the target spectrum,
$y\in\R$ and $\ell\in\mathbb Z$,
\begin{equation}\label{eq:upper}
 \begin{aligned}
 e^{-\Delta/2}\Ps(Y\in E_y)&\le C_w d^{-1/2},\\
 e^{-\Delta/2}\Ps(Y\in E_y,T=\ell)&\le C_w d^{-1}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Call an index regular if $r/2\le x_i\le3r/2$. If fewer than $d/2$
indices are regular, Lemma~\ref{lem:gap} gives $\Delta\ge c_2d$ for
some $c_2>0$. This proves the first bound in this case. Otherwise,
continuity and $0<u(z)<1$ for $z>0$ give a fixed $0<\beta<1/2$ such
that $u(x_i)\in[\beta,1-\beta]$ on the regular indices.

We flag each regular index independently with probability $2\beta$.
At a flagged index a fair coin decides whether the label is missed.
At an unflagged regular index the miss probability is
$(u(x_i)-\beta)/(1-2\beta)$. This mixture gives the required
independent Bernoulli indicators. The number $M$ of flags
has mean at least $\beta d$ and variance at most $d$. By Chebyshev's
inequality, $\Ps(M<\beta d/2)=O(d^{-1})$.

Conditional on the flags and the unflagged indicators, we can generate
the remaining misses by a uniform permutation of the $M$ flagged
indices and an independent draw $K\sim\Bin(M,1/2)$. The first $K$
indices are missed. Each subset of size $k$ has probability
$\Pr(K{=}k)/\binom{M}{k}=2^{-M}$. For a fixed order, the smallest
step limits how many prefixes can enter the strip. Each step adds at
least $r/2$ to $Y$, so at most $1+2w/r$ prefix lengths hit $E_y$.
On $M\ge\beta d/2$, each length has
probability $O(d^{-1/2})$ by the binomial estimate. Averaging proves
the first bound.

Finally, conditional on all label counts, $T=\ell$ requires $X_0=\ell-L$.
Since $R>1$, the independent null count has mean $\nu d$ with $\nu>0$.
Its maximal point mass is $O(d^{-1/2})$, giving the second inequality.
\end{proof}

For the lower bounds, fix $0\le B<\infty$ and consider the central range
\begin{equation}\label{eq:center}
 |y-\alpha d|\le B\sqrt d,\qquad
 \ell\in\mathbb Z,\qquad |\ell-\lambda d|\le B\sqrt d .
\end{equation}

\begin{lemma}[One residual label]\label{lem:witness}
For $q^{(d)}$ in Theorem~\ref{thm:main}, uniformly on~\eqref{eq:center},
\begin{equation}\label{eq:witness}
 \begin{aligned}
  \Ps(y\le Y<y+r)&\asymp_B d^{-1/2},\\
  \Ps(y\le Y<y+r,T=\ell)&\asymp_B d^{-1}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Since $0<r\le1$ implies $[y,y+r)\subseteq[y,y+1)$, the width-$r$ upper
bounds follow from~\eqref{eq:attain} and~\eqref{eq:upper} with $w=1$.
For the lower bounds, we consider the event that the residual label of
weight $z_d=d(1-r)+r$ has miss indicator $\eta$. If $s>a$ this is a
miss, which has probability at least $1/2$ because $e^{(s-a)z_d}\ge1$.
If $s\le a$ it is a hit, whose probability is
$(1-e^{-az_d})/D(z_d)\ge(1-e^{-ar})/2$. At $s=a$ all weights equal one.

Independently, the number of missed ordinary labels has distribution
$\Bin(d-1,u(r))$. The first count that puts $Y$ at or above $y$ is
\begin{equation}\label{eq:round}
 k=\left\lceil\frac{y-\eta z_d}{r}\right\rceil
   =\left\lceil du(r)-\eta+\frac{y-\alpha d}{r}\right\rceil ,
\end{equation}
using~\eqref{eq:means}. Rounding up puts $rk+\eta z_d$ in $[y,y+r)$
even when $y$ is a lattice point. The chosen $k$ differs from
$(d-1)u(r)$ by $O_B(\sqrt d)$, and by only $O(1)$ when $y=\alpha d$.
Since $0<u(r)<1$, it is feasible for all large $d$. Its probability
is at least $c_B/\sqrt d$, proving the first lower bound.

For a seen residual label, the conditional mean count differs from
its Poisson parameter by at most one, even if the residual weight
grows with $d$. Thus for every such indicator pattern,
\eqref{eq:means} and~\eqref{eq:positive} give
\begin{equation}\label{eq:count}
 \begin{aligned}
 \Es[L\mid(A_i)]
   &=(d-1-k)h(r)+(1-\eta)h(z_d)\\
   &=d\big(\mu(r)+(1-\eta)a(1-r)\big)+O_B(\sqrt d)\\
   &=d(\lambda-\nu)+O_B(\sqrt d).
 \end{aligned}
\end{equation}
By the conditional variance bound and Chebyshev's inequality, $L$ lies
within $C_B\sqrt d$ of $d(\lambda-\nu)$ with conditional probability
at least $1/2$. There $\ell-L$ is an integer within $(B+C_B)\sqrt d$
of $\nu d$, hence nonnegative for large $d$. The independent $X_0$
hits it with probability at least $c'_B/\sqrt d$. This gives the joint
lower bound without assuming independence of $Y$ and $T$.
\end{proof}

\section{The fixed-budget tail}\label{sec:tail}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The optimizer and rate assertions follow from Sections~\ref{sec:envelope}
and~\ref{sec:tilt}. We partition $[y,\infty)$ into the strips
$[y+j,y+j+1)$ for integers $j\ge0$. On strip $j$ the weight in
\eqref{eq:transfer} is at most $e^{-sj}$. Thus
\[
 \Es\!\left[e^{-s(Y-y)}\ind_{\{Y\ge y,\,T=n\}}\right]
 \le \frac{C_1 e^{\Delta/2}}{d}\sum_{j\ge0}e^{-sj}
 =\frac{C_1 e^{\Delta/2}}{d(1-e^{-s})}
\]
by~\eqref{eq:upper}. This estimate uses only half of the loss
in~\eqref{eq:outside}. The remaining half gives a penalty in the
tail bound. After thinning, we obtain for every admissible $p,q$
and all $y\in\R$
\begin{equation}\label{eq:tail}
 P_{n,p}(Y\ge y)\le
 C d^{-1/2}\exp\{-dI-s(y-\alpha d)-\Delta/2\}.
\end{equation}

For the lower bound we use $q^{(d)}$ and $p^-$. The weight
in~\eqref{eq:transfer} on $[y,y+r)$ is at least $e^{-sr}$.
Whenever $|y-\alpha d|\le B\sqrt d$, \eqref{eq:witness} applies
with $\ell=n$ after increasing $B$ to at least one to cover the floor.
The joint probability of order $d^{-1}$ thus contributes a factor of
order $d^{-1/2}$ after conditioning. By~\eqref{eq:attain}
and~\eqref{eq:outside} we obtain
\begin{equation}\label{eq:lower}
 \Pn(y\le Y<y+r)\ge
 c_B d^{-1/2}\exp\{-dI-s(y-\alpha d)\}.
\end{equation}
At $y=\alpha d$ this gives the strip bound for $S_n$. Every allowed
rule misses at least as much mass on each path, so the tail lower
bound holds for all of them.

On a compact subset of the parameter range, $s,t,r,\nu$ are continuous
and bounded away from zero. Moreover $u(r)$ stays away from zero and
one. Both gap values at $r/2$ and $3r/2$ have positive minima, and the
regular miss probabilities stay in a compact subinterval of $(0,1)$.
The two lower bounds for the prescribed residual status, $1/2$ and
$(1-e^{-ar})/2$, have positive minima even on sets crossing $s=t/R$.
The point probability estimates, the conditional variance bound and
the geometric sum are uniform on the same compact set.
\end{proof}

\section{Which targets attain the sharp order?}\label{sec:class}

Inequality~\eqref{eq:tail} rules out an unbounded sequence of losses
if the tail is to have the sharp order. For the converse, bounded
loss forces all but a bounded number of weights to lie near $r$.
A strip slightly wider than $r$ then catches the first step across
its left endpoint. All losses in this section are evaluated at the
optimizing pair $(s,t)$.

\begin{theorem}[Local bounds at bounded loss]\label{thm:bounded}
Fix $D_0,B\ge0$ finite and $w>r$. Uniformly for spectra with
$\Delta\le D_0$ and centers satisfying~\eqref{eq:center},
\begin{equation}\label{eq:bounded}
 \begin{aligned}
 \Ps(y\le Y<y+w)&\asymp d^{-1/2},\\
 \Ps(y\le Y<y+w,T=\ell)&\asymp d^{-1},\\
 \Ps(T=\ell)&\asymp d^{-1/2},\\
 \Ps(y\le Y<y+w\mid T=\ell)&\asymp d^{-1/2}.
 \end{aligned}
\end{equation}
The constants may also depend on $D_0,B,w$. For $q^{(d)}$ these
conclusions hold with $w=r$.
\end{theorem}

\begin{proof}
\emph{Exceptional labels.}
We take $0<\epsilon<r/2$ so small that $r+\epsilon<w$ and the quadratic
bound of Lemma~\ref{lem:gap} holds for $|z-r|\le\epsilon$.
Let $G=\{i:|x_i-r|\le\epsilon\}$. The gap estimates,
\eqref{eq:gap} and Cauchy--Schwarz give
\begin{equation}\label{eq:good}
 |G^c|=O(1),\qquad
 \sum_{i\in G}(x_i-r)^2=O(1),\qquad
 \sum_{i\in G}|x_i-r|=O(\sqrt d).
\end{equation}
We consider the event that every label of weight below $r-\epsilon$
is missed and every label of weight above $r+\epsilon$ has miss
indicator $\eta$. Since $u$ has a positive minimum on $[0,r]$ and
the residual probability estimates in
Lemma~\ref{lem:witness} hold for every $z\ge r$, these finitely many
requirements have joint probability bounded below by a positive
constant. The small exceptions carry total weight $O(1)$. The large
ones carry $(1-r)d+O(\sqrt d)$ by~\eqref{eq:good} and $\sum_i x_i=d$.
Together they contribute $\eta(1-r)d+O(\sqrt d)$ to $Y$.

\smallskip
\noindent\emph{Crossing a central strip.}
Conditional on these choices, the remaining indicators are independent.
Since $zu(z)$ is Lipschitz on $[r-\epsilon,r+\epsilon]$,
the conditional mean of $Y$ is
\[
 \eta(1-r)d+dru(r)+O(\sqrt d)=\alpha d+O(\sqrt d)
\]
by~\eqref{eq:means} and~\eqref{eq:good}. Its conditional variance is
$O(d)$ because the remaining weights are bounded.

The flag construction of Lemma~\ref{lem:upper} applies to $G$.
Given the flagged set $F$ and all unflagged indicators, only the
fair coins remain to determine $Y$. Write $M=|F|$ and let $Y_0$ be the
contribution already determined. The new conditional mean is
\[
 W=Y_0+\tfrac12\sum_{i\in F}x_i .
\]
Conditional on the prescribed exceptional indicators, $W$ has the
same expectation as $Y$ and, by the law of total variance, at most
the variance of $Y$. The mean of $M$ is $2\beta|G|$ and its variance
is $O(d)$. Chebyshev's inequality and a union bound therefore
give constants $c_3,C_3>0$ such that, with probability at least $1/2$,
\[
 M\ge c_3d,\qquad |W-y|\le C_3\sqrt d .
\]

On this event, the last bound in~\eqref{eq:good} controls the sum of
the absolute deviations over every prefix of every permutation $\pi$
of $F$. Thus, uniformly in the prefix length $k$,
\[
 Y_k=Y_0+\sum_{j=1}^k x_{\pi(j)}=Y_0+rk+O(\sqrt d),\qquad
 W=Y_0+rM/2+O(\sqrt d).
\]
Since $M\ge c_3d$ and $|W-y|\le C_3\sqrt d$, we have $Y_0<y<Y_M$
for large $d$. At the first $k$ with $Y_k\ge y$, the step is at most
$r+\epsilon<w$, so $Y_k<y+w$. This is where the extra width is needed.
Subtracting the estimates for $Y_k$ and $W$ gives
$|k-M/2|=O(\sqrt d)$. Since $M\ge c_3d$, this distance is also
$O(\sqrt M)$.

Once the flags and the unflagged indicators are known, the permutation
determines this crossing index before the independent binomial draw.
The $\Bin(M,1/2)$ prefix length therefore equals this $k$ with
probability at least $c_4/\sqrt d$. Averaging over permutations
and including the probability of the prescribed exceptional indicators
proves the first lower bound in~\eqref{eq:bounded}.

\smallskip
\noindent\emph{Matching the total.}
In every successful pattern satisfying both the forced exceptional
choices and the strip condition $y\le Y<y+w$, the missed weight in $G$
is $dru(r)+O(\sqrt d)$ by~\eqref{eq:means} and the exceptional
contribution.
Replacing the missed weights there by $r$ costs $O(\sqrt d)$
by~\eqref{eq:good}. Thus $du(r)+O(\sqrt d)$ labels in $G$ were missed.
The function $h$ is Lipschitz on the regular interval, and by
\eqref{eq:positive} each seen exceptional label contributes its weight
times $a$ up to an error of at most one. It follows that
\[
 \begin{aligned}
 \Es[L\mid(A_i)]&=d(1-u(r))h(r)+(1-\eta)a(1-r)d+O(\sqrt d)\\
                &=d(\lambda-\nu)+O(\sqrt d).
 \end{aligned}
\]
The argument following~\eqref{eq:count} now applies to every such
pattern. By Chebyshev's inequality, $L$ lies within $O(\sqrt d)$ of
this mean with conditional probability at least $1/2$.
For each such value of $L$, the independent null count hits $\ell-L$
with probability of order $d^{-1/2}$. This proves the joint lower
bound. The first two upper bounds follow from~\eqref{eq:upper}
because $\Delta\le D_0$.

The count marginal satisfies $\Ps(T=\ell)\gtrsim d^{-1/2}$. Indeed,
the disjoint strips starting at $\alpha d+jw$ with
$j=0,\ldots,\lfloor\sqrt d/w\rfloor$ all satisfy~\eqref{eq:center}
with $B+1$ in place of $B$. There are $\asymp\sqrt d$ such strips,
each contributing at least a constant times $d^{-1}$ to the marginal.
The maximal point mass of the independent $X_0$ gives the reverse
bound. Dividing the joint estimate by the marginal now proves the
last line of~\eqref{eq:bounded}. For $q^{(d)}$, the same argument
applies at width $w=r$ by Lemma~\ref{lem:witness}.
\end{proof}

\begin{corollary}[Characterization of the sharp order]\label{cor:sharp}
For any sequence of targets, at their respective worst query laws,
\[
 \Pn(Y\ge\alpha d)\asymp d^{-1/2}e^{-dI}
 \quad\Longleftrightarrow\quad \Delta=O(1).
\]
More precisely, if $\Delta\le D_0$, $w>r$ and $|y-\alpha d|\le B\sqrt d$,
then
\[
 \Pn(y\le Y<y+w)\asymp
 d^{-1/2}\exp\{-dI-s(y-\alpha d)\}.
\]
\end{corollary}

\begin{proof}
The two-sided strip estimate follows from~\eqref{eq:transfer}
and~\eqref{eq:outside}. On the strip the exponential weight in the
expectation lies between $e^{-sw}$ and one, and the joint probability
has order $d^{-1}$ by~\eqref{eq:bounded} with $\ell=n$ and $B$
increased to at least one.

For bounded loss, the strip with $w=2$ and $y=\alpha d$ gives the
tail lower bound, while~\eqref{eq:tail} gives the upper bound.
Conversely, if the loss is unbounded, it tends to infinity along a
subsequence. The factor $e^{-\Delta/2}$ in~\eqref{eq:tail} then
precludes a positive uniform lower bound on the stated scale.
\end{proof}

\paragraph{Splitting the residual mass.}
For $r<1$ and a fixed positive integer $h$, suppose that $d-h$ labels
have mass $r/d$ each. The remaining mass may be split arbitrarily
among the other $h$ labels. Since $\gamma=0$, each of their gaps is
at most $\log 2$. Hence $\Delta\le h\log 2$ and every such split
attains the sharp order. In particular, the single residual label in
Theorem~\ref{thm:main} is one of many possible choices.

\subsection*{An empty unit strip at the equality tilt}
\phantomsection\addcontentsline{toc}{subsection}{An empty unit strip at the equality tilt}

If $r<1$, width one suffices in Theorem~\ref{thm:bounded}. At $r=1$,
Lemma~\ref{lem:witness} still gives width one for the uniform target.
We now construct targets with bounded loss for which
$[\alpha d,\alpha d+1)$ is empty in infinitely many dimensions, even
after conditioning on the query count.

The example uses
\[
 R=2,\qquad \alpha=1/\sqrt3,\qquad a=\log(2+\sqrt3),
 \qquad \lambda=(1+\alpha)a.
\]
For $x=1/\sqrt3$, integration of $2/(1-x^2)$ gives
\[
 a=\log\frac{1+x}{1-x}>2(x+x^3/3)=\frac{20}{9\sqrt3}.
\]
Thus $\lambda>20(\sqrt3+1)/27>2$ and $\alpha>1/2>R/(e\lambda)$.
Since $e^{-a}=2-\sqrt3$, Proposition~\ref{prop:curve} gives
$s=t/R=a$ and $r=1$.

For each integer $j\ge1$, write $m+k\sqrt3=(2+\sqrt3)^j$. The positive
integers $m,k$ satisfy $m^2-3k^2=1$ and $m\to\infty$. In dimension
$d=m+1$ the target has $m$ equal masses $1/m$ and one zero. Then
\[
 \Delta=\delta(0)+m\delta(1+1/m)=O(1),
\]
since $\delta(1)=\delta'(1)=0$ and $\delta$ is smooth near one.
Every attainable $Y$ is a multiple of $d/m$. But
\[
 \varepsilon=\frac{m}{\sqrt3}-k
   =\frac{1}{\sqrt3(m+\sqrt3 k)}\in(0,1/d),\qquad
 \alpha d=\frac{d}{m}(k+\varepsilon).
\]
Indeed, $\sqrt3 m+3k>m+1=d$ since $k\ge1$, which gives
$\varepsilon<1/d$. The next multiple lies
$(d/m)(1-\varepsilon)>1$ above $\alpha d$.
The strip is therefore empty under every count law. By
Corollary~\ref{cor:sharp}, the fixed-budget tail at $p^-$ still has
the sharp order along these dimensions.

\section{Finite checks}\label{sec:checks}

In Table~\ref{tab:cases}, $A=a/\log 2$, $E=e^{sr}$ and $F=e^{ar}$
are integers. Thus $u(r)=E/(E+F-1)$ and $D(r)=(E+F-1)/F$ are rational.
With $v=\min(E,F)$ and $V=\max(E,F)$ we obtain
\[
 r(E+F-1)g'(r)=v\log v-(v-1)\log V .
\]
The program \texttt{verify.py} compares $v^v$ and $V^{v-1}$ to check
the slope, tests~\eqref{eq:means} exactly and encloses logarithms by
rational bounds. At $r=1$ the slope is zero in row four and strictly
positive on opposite sides of $s=a$ in the last two rows.

\begin{table}[!htbp]
\centering
\caption{Rate enclosures for six optima, with $t=RA\log 2$ and $s=(\log E)/r$.}
\label{tab:cases}
\medskip
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccccccl@{}}
\toprule
$R$ & $\lambda/\log 2$ & $\alpha$ & $A$ & $E$ & $r$ & Tilt & Interval for $I$\\
\midrule
$2$   & $38/5$ & $1/5$   & $4$ & $2$ & $1/2$ & $s<a$ & $[0.0470653,0.0470654]$\\
$2$   & $22/7$ & $4/7$   & $2$ & $4$ & $1$   & $s=a$ & $[0.1637887,0.1637888]$\\
$2$   & $22/5$ & $19/20$ & $4$ & $4$ & $1/4$ & $s>a$ & $[1.6001681,1.6001682]$\\
$3/2$ & $13/5$ & $2/5$   & $2$ & $2$ & $1$   & $s<a$ & $[0.0347503,0.0347504]$\\
$2$   & $10/3$ & $1/2$   & $2$ & $3$ & $1$   & $s<a$ & $[0.1029951,0.1029952]$\\
$3$   & $5$    & $5/8$   & $2$ & $5$ & $1$   & $s>a$ & $[0.2514826,0.2514827]$\\
\bottomrule
\end{tabular*}
\end{table}

In the first row, $d=5$ gives $n=26$ and
$q^{(5)}=(2,2,2,2,12)/20$. Among the 192 unordered targets with masses
in twentieths, the uniform target maximizes the tail on this grid.
The ratio of the tail for $q^{(5)}$ to the grid maximum lies in
$[0.95271,0.95272]$. Thus the proposed target can be strictly
suboptimal in finite dimensions.

At $d=35,70,140$ the program checks the tilted probability that
exactly $k$ ordinary labels are missed, $A_d=\eta$ and $T=n$, with
$k$ from~\eqref{eq:round} at $y=\alpha d$. It also tests 1,975 distinct
case and sorted-spectrum pairs, 315 strips of width two for unequal
weights, and the first twelve cases of the empty-strip construction.
The program counts outcomes with integers and encloses real quantities
between rational bounds, rounding outwards. The ceiling function
(\texttt{ceil}) rounds the grid threshold and the endpoints of the
central range up to lattice points.
These finite checks illustrate the estimates. The proofs above establish
uniformity and the existence of infinitely many empty strips.

\section*{Formalization}
\phantomsection\addcontentsline{toc}{section}{Formalization}
{\emergencystretch=3em
The accompanying Lean~4.35.0 archive
(\nolinkurl{generative-missed-mass-bounds-lean4.tar.gz}) formalizes
Theorems~\ref{thm:main} and~\ref{thm:bounded},
Lemmas~\ref{lem:gap}, \ref{lem:upper}, and~\ref{lem:witness},
Proposition~\ref{prop:curve}, and Corollary~\ref{cor:sharp} in the
\texttt{MissedMass} namespace. The formal model starts with randomized
full-history reporting kernels. For these kernels, \nolinkurl{rule_lower}
and \nolinkurl{minimax_reduction} prove the minimax reduction.
Section~\ref{sec:model} explains how a sequential rule induces such a
kernel. The formal proof of the local bounds uses discrete integration
by parts and a change of Bernoulli probabilities in place of the
permutation argument.

The archive proves compact uniformity
(\texttt{CompactUniform} and \nolinkurl{compact_uniform}).
The loss bound \nolinkurl{residual_split} yields the assertion about
splitting the residual mass via Corollary~\ref{cor:sharp}.
The result \nolinkurl{Lattice.sharp_empty_strips} gives the infinite
Pell family of empty unit strips. The proofs use only Lean's standard
axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
The archive records independent checks by \texttt{leanchecker} and
\nolinkurl{nanoda_bin}. The finite calculations in
Section~\ref{sec:checks} (\texttt{verify.py}) supply no premise to
the formal proofs. The repository \texttt{README.md} explains how to
check the archive offline.
\par}

\section*{AI Disclosure}
\phantomsection\addcontentsline{toc}{section}{AI Disclosure}
\begingroup
\emergencystretch=2em
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{9}
\phantomsection\addcontentsline{toc}{section}{References}
\bibitem{BBO}
Anna Ben-Hamou, St\'ephane Boucheron, and Mesrob I.~Ohannessian.
Concentration inequalities in the infinite urn scheme for occupancy
counts and the missing mass, with applications.
\emph{Bernoulli}, 23(1), 249--287, 2017.
\href{https://doi.org/10.3150/15-BEJ743}{\nolinkurl{doi:10.3150/15-BEJ743}}
(\href{https://arxiv.org/abs/1412.8652}{\nolinkurl{arXiv:1412.8652}}).

\bibitem{BK}
Daniel Berend and Aryeh Kontorovich.
The missing mass problem.
\emph{Statistics \& Probability Letters}, 82(6), 1102--1110, 2012.
\href{https://doi.org/10.1016/j.spl.2012.02.014}{\nolinkurl{doi:10.1016/j.spl.2012.02.014}}
(\href{https://arxiv.org/abs/1111.2328}{\nolinkurl{arXiv:1111.2328}}).

\bibitem{BK13}
Daniel Berend and Aryeh Kontorovich.
On the concentration of the missing mass.
\emph{Electronic Communications in Probability}, 18, no.~3, 1--7, 2013.
\href{https://doi.org/10.1214/ECP.v18-2359}{\nolinkurl{doi:10.1214/ECP.v18-2359}}
(\href{https://arxiv.org/abs/1210.3248}{\nolinkurl{arXiv:1210.3248}}).

\bibitem{DZW}
Paul Dupuis, Jim (Xiao) Zhang, and Philip Whiting.
Refined Large Deviation Asymptotics for the Classical Occupancy Problem.
\emph{Methodology and Computing in Applied Probability}, 8(4), 467--496, 2006.
\href{https://doi.org/10.1007/s11009-006-0425-x}{\nolinkurl{doi:10.1007/s11009-006-0425-x}}.

\bibitem{Long26}
Christopher D.~Long.
Four Missing-Mass Extremizer Problems: Phase diagrams, fixed samples,
and fixed-threshold tails.
Preprint, November 26, 2026.
\href{https://github.com/long-mathematics/missing-mass-good-turing/blob/0bf8182b32e057b1e5c7c61c9355606e16bedcf6/paper/main.pdf}{\nolinkurl{github.com/long-mathematics/missing-mass-good-turing@0bf8182}}.

\bibitem{LongHexA}
Christopher D.~Long.
Extremizers of the expected missing mass under an entropy constraint.
Hexagon preprint, November 20, 2026.
\href{https://hexagonmath.org/2611.00732v1}{\nolinkurl{hexagon:2611.00732v1}}.

\bibitem{LongHexB}
Christopher D.~Long.
Minimax estimation of the missing mass under an entropy constraint.
Hexagon preprint, December 15, 2026.
\href{https://hexagonmath.org/2612.02316v1}{\nolinkurl{hexagon:2612.02316v1}}.

\bibitem{MO}
David McAllester and Luis Ortiz.
Concentration Inequalities for the Missing Mass and for Histogram Rule
Error.
\emph{Journal of Machine Learning Research}, 4 (October), 895--911, 2003.
\href{https://www.jmlr.org/papers/v4/mcallester03a.html}{\nolinkurl{jmlr.org/papers/v4/mcallester03a.html}}.
\end{thebibliography}
\end{document}